\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\hypersetup{pdftitle={Weighted binomial periods at base minus 192},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}

\newcommand{\proofto}[1]{\hfill\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}
\allowdisplaybreaks[1]
\newcommand{\vp}{v_p}
\newcommand{\ZZ}{\mathbb Z_p}

\title[Weighted binomial periods]{Weighted binomial periods at base $-192$}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'{c}}
\address{Independent researcher, Croatia}
\date{December 30, 2026}
\newcommand{\tate}{\mathcal T}

\newcommand{\res}{\mathcal R}
\begin{document}
\begin{abstract}
We propose a proof of the transfer and integral divisibility in
Zhi-Wei Sun's Conjecture~42. The digit decomposition of a binomial
convolution takes values in a pair of analytic functions. We reduce
such pairs to three scalar moments, keeping both endpoint terms.
A quadratic substitution reduces the differential system to the
symmetric square of the Legendre equation. We prove a scalar
endomorphism lemma for this system by solving at the three punctures
and bounding the matrix entries at infinity. Its reflection symmetry,
a quadratic form and a determinant give the exact multiplier of the
weighted sum. A separate argument with ternary digits handles
the prime dividing the odd part of the base.
\end{abstract}
\maketitle
\tableofcontents
\section{The problem and its first truncation}
For $k\ge0$ put
\[
 B_k=\binom{2k}{k},\qquad p_k(x)=\sum_{i=0}^k B_i^2 B_{k-i}x^{k-i},
 \qquad u_k=B_k p_k(4).
\]
For $N\ge1$ let $W(N)=\sum_{k=0}^{N-1}(4k+1)u_k/(-192)^k$.
For a prime $p$ let $\Q_p$ denote the field of $p$-adic numbers, $\ZZ$ its ring of integers and $\F_p=\Z/p\Z$ its residue field. Normalize the valuation $\vp$ by
$\vp(p)=1$ and write $|x|_p=p^{-\vp(x)}$, with $|0|_p=0$.
For an integer $a$ write $\leg a3$ for the Legendre symbol modulo
three, equal to $0,1,-1$ as $a$ is congruent to $0,1,2$, respectively.
\begin{introtheorem}\label{main}
For each prime $p>3$, with $\varepsilon=\leg p3$, and
every positive integer $n$,
\begin{equation}\label{tr}
 W(pn)-\varepsilon p W(n)\in (pn)^2 B_n\ZZ .
\end{equation}
Moreover for every positive integer $n$ one has
\begin{equation}\label{int}
 n\binom{2n-1}{n-1}\ \bigg|\ (-192)^{n-1} W(n).
\end{equation}
\proofto{endproof}
\end{introtheorem}
These assertions are the second congruence of (i) and part (ii) of
\cite[Conjecture~42]{Sun}. The unweighted assertion
and the initial weighted value follow from earlier work as detailed
in Lemma~\ref{first}. In a representation $p=a^2+3b^2$ the
variables $a,b$ denote integers. Although the numerical base $-192$ also occurs in the recent interpolation theorem of Z.-H. Sun \cite{recentSun}, that work has summand $(5k+1)\binom{2k}{k}^2\binom{3k}{k}/(-192)^k$ rather than the convolution defining $W$. We do not claim its Ramanujan-type congruence.
The digit method for factorial ratios in \cite{PM} motivates the
construction of a Frobenius matrix from finite sums. Here the
sequence $u_k$ has a second order recurrence. We need a reduction
with two boundary coefficients and, in particular, an integral
estimate for the second coefficient at every digit. No restriction
on the carries of $n+n$ is imposed.

\begin{lemma}\label{first}
For primes $p>3$ put $\varepsilon=\leg p3$. Then $W(p)\equiv\varepsilon p\bmod p^2$ and
\[
 \sum_{k=0}^{p-1}\frac{u_k}{(-192)^k}\equiv
 \begin{cases}4a^2-2p&\text{if }p=a^2+3b^2\equiv1\bmod3,\\
 0&\text{if }p\equiv2\bmod3
 \end{cases}\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
Put $H_p(y)=\sum_{k<p}(4k)!y^k/k!^4$ and $y=t(1-64t)$.
The identity recorded in \cite[Remark~42]{Sun} is
\[
 u_j=\sum_{k=0}^j\frac{(4k)!}{k!^4}\binom{k}{j-k}(-64)^{j-k},
\]
where a binomial coefficient is zero if its lower index exceeds the
upper one. Expanding $t^k(1-64t)^k$ therefore gives equality
through degree $p-1$ of $\sum_{k<p}u_k t^k$ and $H_p(y)$.
Every term of larger degree has $2k\ge p$, whence $(4k)!/k!^4$
is divisible by $p^2$. Apply $1+4t\partial_t$ to the resulting
polynomial congruence. At $t=-1/192$ one has $y=-1/144$ and
$t y'/y=5/4$. Thus $W(p)\equiv H_p(y)+5yH_p'(y)\bmod p^2$.
Set $G_k=B_k B_{2k}$. The case of the $p$-adic Clausen congruence
needed here is due to Zhi-Hong Sun \cite[Theorem~4.1]{SunLP}.
Take his variable to be $1/48$, so that
$(1/48)(1-64/48)=-1/144$. Equivalently, take $\alpha=1/4$
and $z=4/3$ in the general congruence of Zhi-Wei Sun recorded
in \cite[(1.10) and the adjoining attributions]{WS}. This gives
\[
 H_p(-1/144)\equiv \left(\sum_{k=0}^{p-1}G_k/48^k\right)^2
 \pmod{p^2}.
\]
Indeed, writing $(a)_k=\prod_{i=0}^{k-1}(a+i)$, we have
\[
 \frac{(1/4)_k(3/4)_k}{k!^2}=\frac{G_k}{64^k},\qquad
 \frac{(1/2)_k}{k!}=\frac{B_k}{4^k},\qquad
 \frac{4z(1-z)}{256}=-\frac1{144}.
\]
These coefficient identities follow by dividing consecutive terms.
By the Wang--Sun evaluation reproduced in \cite[Lemma~2.5]{ZH} the inner sum
is congruent to $\leg a3(2a-p/(2a))$ modulo $p^2$ when
$p=a^2+3b^2\equiv1\bmod3$, and is divisible by $p$ when
$p\equiv2\bmod3$. In the first case $3\nmid a$ and $p\nmid a$,
so squaring gives $4a^2-2p$ modulo $p^2$. To recall why the first
case admits a representation, choose a nontrivial cube root of
unity $v$ modulo $p$, and put $\omega=(-1+\sqrt{-3})/2$.
The ring $\Z[\omega]$ is Euclidean for the norm
$N(m+n\omega)=m^2-mn+n^2$. Rounding both coordinates of a quotient
gives an error of norm at most $3/4$. Thus the kernel of the
surjection $\Z[\omega]\to\F_p$ sending $\omega$ to $v$ is
principal. Its generator has norm $p$, since the index of the
principal ideal is the absolute determinant of multiplication by
the generator, namely its norm. Modulo two the ring is the field of
four elements and its nonzero classes are represented by
$1,\omega,\omega^2$. Multiplying by one of these units we can
make the generator $m+2b\omega$. Its norm is $(m-b)^2+3b^2$.
In the second case the
square vanishes modulo $p^2$.
For $p>5$, \cite[Theorem~2.9]{ZH} gives
\[
 5yH_p'(y)\equiv
 \begin{cases}
 3p-4a^2&p\equiv1\bmod3,\\
 -p&p\equiv2\bmod3
 \end{cases}\pmod{p^2}.
\]
Adding gives the asserted first weighted value.
For $p=5$ the
five summands of $H_5(y)$ reduce to $1,4,20,0,0$ modulo $25$.
Their sum is zero and their weighted sum is $20$ modulo $25$.
\end{proof}

\section{Dependencies of the transfer argument}
We indicate how the precision of the desired congruence enters the
proof. After normalization the summand is a product of a central
binomial coefficient and a convolution. First we split the latter
into its $p$ residue classes. The two independent values needed at the
shorter length are $c_n$ and $n^2c_{n-1}$, with $c_n=p_n(4)/16^n$
and $c_{-1}=0$. The multiplier of the second value has to be
divisible by $p^2$. This explains why divisibility modulo $p$ of a
single truncation is insufficient. We prove the estimate directly
including the small prime $5$.

\begin{center}
\begin{tikzpicture}[n/.style={draw,rounded corners=2pt,font=\footnotesize,align=center,text width=3.5cm,minimum height=9mm},a/.style={-{Stealth[length=1.8mm]}}]
\node[n] (x) at (0,0) {Convolution recurrence\\and residue classes};
\node[n] (j) at (4.35,0) {Endpoint reduction\\to three moments};
\node[n] (k) at (8.7,0) {Scalar endomorphisms\\Lemma~\ref{comp}};
\node[n] (y) at (0,-1.6) {Reflection of the\\Legendre equation};
\node[n] (z) at (6.55,-1.6) {Mixed eigenline\\Lemma~\ref{eigen}};
\node[n,very thick,fill=blue!8] (t) at (3.15,-3.1) {Transfer \eqref{tr}};
\node[n,very thick,fill=blue!8] (u) at (8,-3.1) {Divisibility \eqref{int}};
\foreach \i/\j in {x/j,j/z,k/z,y/z,z/t,t/u}\draw[a] (\i)--(\j);
\draw[a] (j)--(k);
\end{tikzpicture}

{\footnotesize Arrows point from the ingredients to their consequences. The shaded boxes are the two conclusions of Theorem~\ref{main}.}
\end{center}
The three remainders form a differential system. The norm estimates
in Section~4 allow us to use this system on annuli. After a quadratic
substitution the scalar endomorphism lemma compares two maps whose
endpoints vary. A reflection then singles out the weight $1+4k$. The
determinant and a quadratic form together fix the exact multiplier.
This argument is independent of Lemma~\ref{first}. To deduce the
integral statement we supplement the transfer with direct estimates
at the primes dividing $192$.

\section{An analytic decomposition of the convolution}
Fix a prime $p>3$ and let $\varepsilon=\leg p3$ for the rest of the proof. Put $h=(p-1)/2$, $b_n=B_n/4^n$,
$c_n=p_n(4)/16^n$, $c_{-1}=0$ and
\[
 F(z)=\sum_{n\ge0} b_n^2z^n,\qquad
 P(z)=\sum_{n\ge0} c_nz^n=(1-z)^{-1/2}F(z).
\]
Here $P$ has the stated product expansion since
$c_n=\sum_{i=0}^n b_i^2 b_{n-i}$ and $\sum_{j\ge0} b_j z^j=(1-z)^{-1/2}$.
Write $\theta_z=z\partial_z$ and $[z^n]$ for coefficient extraction. The ratio
$b_{n+1}/b_n=(n+1/2)/(n+1)$ gives
$\theta_z^2 F=z(\theta_z+1/2)^2 F$. Differentiating
$F=(1-z)^{1/2}P$ twice with $u=z/(2(1-z))$ gives
\[
 \theta_z F=(1-z)^{1/2}(\theta_z-u)P,\quad
 \theta_z^2 F=(1-z)^{1/2}
 (\theta_z^2-2u\theta_z+u^2-\theta_z(u))P.
\]
Substituting $\theta_z(u)=z/(2(1-z)^2)$ in the equation for $F$
yields
\[
 (1-z)^2\theta_z^2P=2z(1-z)\theta_zP+z(3/4-z)P.
\]
In degree $n+1$ this reads
\begin{equation}\label{rec}
 (n+1)^2 c_{n+1}=R(n)c_n-n^2 c_{n-1},
 \qquad R(x)=2x(x+1)+3/4.
\end{equation}
Write $\tate=\ZZ\langle x\rangle$ for the series with coefficients
in $\ZZ$ tending to zero, with the supremum norm on coefficients.
A series is called overconvergent if its coefficients have valuations
$\ge\delta j-C$ in degree $j$ for some $\delta>0$ and constant $C$.

\begin{lemma}\label{bin}
For $-h\le s\le h$ let $e_s(n)=b_{pn+s}/b_n$ at $n\ge0$, with
negative subscripts giving zero. The functions extend to $\tate$.
The coefficients of $e_s$ and $d_s=e_s^2$ in degree $i$ have
valuation at least $i-\vp(i!)$. For $s<0$, $d_s\in p^2x^2\tate$.
These same coefficient estimates for $e_s$ hold up to $s=p-1$.
\end{lemma}
\begin{proof}
After the factors divisible by $p$ have been removed, $e_0(n)$ is the
product for $0\le k<n$ of
\[
 C(k)=\frac{\prod_{1\le a\le p,\ a\ne h+1}(pk+a-1/2)}
                 {\prod_{a=1}^{p-1}(pk+a)}.
\]
The numerator representatives are the denominator representatives
in some order, up to multiples of $p$. Thus $C(0)\equiv1\bmod p$.
The coefficient of $k^m$ in $\log C(k)$ for $m\ge1$ is
$(-1)^{m-1}p^m/m$ times the difference of the two sums of inverse
$m$th powers. Pairing representatives, each difference is divisible
by $p^{1+\vp(m)}$. In fact the coefficient
$\binom{-m}j=(-m/j)\binom{-m-1}{j-1}$ in $(1+pu)^{-m}$
multiplies a power of valuation at least $j$, and
$j-\vp(j)\ge1$ for $j\ge1$. Consequently the
coefficient has valuation at least $m+1$.
Now $\sum_{k<n}k^m$ has degree $m+1$ and its coefficients have
valuation at least $-\lfloor\log_p(m+1)\rfloor$. Indeed expand $k^m$
as an integral linear combination of $j!\binom kj$ and sum to
$j!\binom n{j+1}$. Since $a-\lfloor\log_p a\rfloor$ is nondecreasing
and only summands with $m+1\ge i$ can contribute to degree $i$,
the coefficient in degree $i\ge1$ of the resulting interpolation
of $\log e_0$ has valuation at least
$i-\lfloor\log_p i\rfloor\ge i-\vp(i!)$. The sum converges in the
coefficient norm. Its constant term is zero, and all other
coefficients lie in $p\ZZ$, so the exponential converges in $\tate$.
At nonnegative integer arguments the logarithms of the factors in
$1+p\ZZ$ exponentiate back to their original product. Exponentiation
retains the last bound, since
$i!/\prod_j((j!)^{m_j}m_j!)$ counts set partitions of prescribed
block multiplicities $\sum j m_j=i$. Products retain it by binomial
integrality. Finally, for $s>0$ multiply $e_0$ by
\[
 \prod_{a=1}^s\frac{px+a-1/2}{px+a},
 \qquad\text{or for }-s\text{ with }s\le h\text{ by }\quad
 \prod_{a=0}^{s-1}\frac{px-a}{px-a-1/2}.
\]
The denominators have unit constant term and the latter product has
a factor $px$. This proves all assertions.
\end{proof}

\begin{proposition}\label{dig}
For $0\le r<p$ there are overconvergent $A_r,D_r\in\tate$ such that
for all $n\ge0$
\begin{equation}\label{digrep}
 c_{pn+r}=A_r(n)c_n+D_r(n)n^2c_{n-1},\qquad
 A_r\in \ZZ+px\ZZ+p^2\tate,\quad D_r\in p^2\tate .
\end{equation}
\end{proposition}
\begin{proof}
We first construct the two coefficients, then check the two low
orders at which the second one might lose a power of $p$.

\smallskip\noindent
\emph{Step 1. Expansion by poles.}
Let $Z=z^p$, $T=(1-Z)^{-1}$, $\theta=\theta_Z$ and
$L=\theta-(T-1)/2$. Write
\[
 E(z)=\frac{(1-z)^p-(1-z^p)}p,\qquad d_{s,i}=[x^i]d_s(x).
\]
Since each nonnegative index is uniquely $pn+s$ with
$-h\le s\le h$, we have
\[
 F(z)=\sum_{s=-h}^h z^s\sum_{n\ge0}d_s(n)b_n^2 Z^n
     =\sum_{s=-h}^h z^s\sum_{i\ge0}d_{s,i}\theta^i F(Z).
\]
The inner series converges coefficientwise by Lemma~\ref{bin}.
Multiplying by $(1-z)^{-1/2}$ and using
$(1-Z)^{-1/2}\theta^i F(Z)=L^iP(Z)$ gives
\begin{equation}\label{expand}
 P(z)=\sum_{\substack{-h\le s\le h\\i,j\ge0}}
 d_{s,i}\binom{-1/2}{j}p^j z^s (1-z)^h E(z)^j
 T^j L^iP(Z).
\end{equation}
Indeed the extra factor is the binomial expansion of
$(1+pET)^{-1/2}$, since $(1-z)^{-1/2}=(1-z)^h((1-z)^p)^{-1/2}$.
Negative $s$ give no unwanted terms because $d_s(0)=0$.
For each coefficient the $j$-sum is finite since $E(0)=0$.

\smallskip\noindent
\emph{Step 2. Reduction.}
Put $F_a=T^a P(Z)$, $H_a=T^a\theta P(Z)$ for $a\ge0$.
As $\theta T=T^2-T$, we have
\begin{align}
 \theta F_a&=H_a+a(F_{a+1}-F_a),\label{fr}\\
 \theta H_a&=(a+2)(H_{a+1}-H_a)-F_{a+2}/4+5F_{a+1}/4-F_a.\label{hr}
\end{align}
Assign order $a$ to $F_a$ and order $a+1$ to $H_a$. Multiplication
by $T$ raises this order by one and each application of $\theta$
raises it by at most one. Thus $T^j L^i P$ is a $\ZZ$-linear combination of $F_a$ with
$a\le m=i+j$ and $H_a$ with $a+1\le m$. Each exponent $r+p\ell$
from $z^s(1-z)^hE^j$ has $-1\le\ell\le j$, since its largest
possible value is $p-1+j(p-1)$. For $\ell\ge0$ one uses
$Z^\ell T^j=(1-T^{-1})^\ell T^j$, which only lowers the pole
order. If $\ell=-1$, then $s<0$ and $i\ge2$. In this case write
\[
 T^j L^i P=\theta^i P+
 Z\left(\sum_{a=1}^j T^a\theta^i P+
 T^j\frac{(L^i-\theta^i)P}{Z}\right).
\]
In the difference divided by $Z$, each occurrence of $(T-1)/2$
supplies $ZT/2$ and moving a derivative across $Z$ replaces it
by $\theta+1$. Thus the expression in parentheses satisfies the
same order bounds, by \eqref{fr}--\eqref{hr}. The exceptional term
at $n+1$ becomes
$(n+1)^{i-2}(R(n)c_n-n^2c_{n-1})$ by \eqref{rec}.

For the remaining terms, $[Z^n]F_0=c_n$ and
\[
 [Z^n]F_1=(1-4n^2)c_n+4n^2 c_{n-1}.
\]
To see the second equality take the difference of the right side
at $n+1$ and $n$ and use \eqref{rec} to get $c_{n+1}$, with initial
value one. Substitute $H_b=(\theta+b)F_b-bF_{b+1}$ in
\eqref{hr}. On bringing the $F_{a+2}$ terms to the left we find
\begin{align*}
 (a+3/2)^2 F_{a+2}
 &=[a(\theta+a+2)+(a+2)(\theta+a+1)+5/4]F_{a+1}\\
 &\quad-[(\theta+a+2)(\theta+a)+1]F_a.
\end{align*}
Indeed the divisor on the left is
$(a+2)(a+1)+1/4=(a+3/2)^2$. In degree $n$, $\theta$ is multiplication
by $n$. Thus each reduced term is a polynomial pair against
$(c_n,n^2c_{n-1})$ of degree at most $2m+2$, losing at most
$2\sum_{a=1}^m\vp(2a-1)$ in valuation. The degree bound follows
inductively since the recurrence for $F_{a+2}$ uses at most two
derivatives on $F_a$ and one on $F_{a+1}$.

\smallskip\noindent
\emph{Step 3. Convergence.}
By Lemma~\ref{bin} the net valuation is at least
\[
 m-\vp(m!)-2\sum_{a=1}^m\vp(2a-1)
 =m+\vp(m!)-2\vp((2m)!).
\]
Here $\binom{-1/2}{j}=(-1)^j b_j$ is integral at $p$, and
$\vp(i!)\le\vp(m!)$. If $p\ge7$, $\vp((2m)!)\le 2m/(p-1)$
gives a bound of at least $m/3$, hence at least two for $m\ge4$
by integrality.
For $m=2,3$ one has $2m<p$. For $p=5$ and $m\ge1$, use
$\vp((2m)!)\le(2m-1)/4$ to obtain at least
$\vp(m!)+1/2$, hence at least two for $m\ge5$ by integrality.
For $m=2,3,4$ the bounds are $2,1,2$. Since $v_5(m!)\ge\lfloor m/5\rfloor$, the lower bound still
grows at least linearly in $m$. Together with the degree
estimate these bounds imply overconvergence. The $m=0$ term is
constant in the first coordinate and zero in the second.

\smallskip\noindent
\emph{Step 4. The exceptional third order at five.}
Take $p=5$ and $m=3$. The top part means the terms of order
three before expressing them in the pair $(c_n,n^2c_{n-1})$.
Only $F_3,H_2$ can require a division by $25$. For $i\ge1$, the
top part of $T^j L^iP$ at $i+j=3$ is
$(i-1)!(H_2-F_3/2)$. Indeed $LP=H_0-F_1/2+F_0/2$
and \eqref{fr}--\eqref{hr} show that the top part of
$L(H_a-F_{a+1}/2)$ is $(a+1)(H_{a+1}-F_{a+2}/2)$.
For $\ell\ge0$, a factor $Z^\ell$ leaves the top part unchanged.
For $\ell=-1$, each replacement of $\theta$ by $\theta+1$
in Step~2 has the same top part, and $(T^j-1)/Z$ has top $T^j$
for $j>0$. For $\ell=-1,j>0$ the top of the sum over $a$ in
Step~2 restores the top of the subtracted $\theta^iP$.
For $\ell=-1,j=0$ one must subtract the top of $\theta^3P$.
Differentiating $2H_1-F_2/4$ gives this top as $23H_2/4-F_3$.
After $H_2=(\theta+2)F_2-2F_3$, the coefficient of $F_3$
is $-25/2$, harmless even with the division by $25$.
Now
\[
 H_2-F_3/2=(\theta+2)F_2-(5/2)F_3
\]
saves one power of five. For $i=0,j=3$ the top coefficient for
each digit comes from reducing $(1-z)^2 E(z)^3\sum_{s=0}^h b_s^2z^s$
modulo $z^5-1$. Since $E(1)=0$, the numerator
contains $(1-z)^5$, which equals $1-z^5$ modulo five. Hence the
coefficient gains one extra factor of five after collecting terms
in each residue class.
Thus the whole order is in $25\tate^2$.

\smallskip\noindent
\emph{Step 5. First order.}
Set $M(z)=\sum_{s=0}^h b_s^2 z^s$ and
$J(z)=\sum_{s=0}^h(d_{s,1}/p)z^s$. The $m=1$ terms involving
$F_1$ have prefactor $-p(1-z)^h(J+EM)/2$, read modulo $z^p-1$
because $ZT=T-1$. All other terms are combinations of $P,\theta P$
with coefficients divisible by $p$. We show
\begin{equation}\label{van}
 J+EM\equiv0\quad\text{in }\F_p[z]/((1-z)^{h+1}).
\end{equation}
Let $q=(2^{p-1}-1)/p$ and $S_a=\sum_{i=1}^a1/i$. Since
$C(0)=b_p/b_1\equiv4^{1-p}\bmod p^2$ by
$B_p=2\prod_{i=1}^{p-1}(1+p/i)\equiv2\bmod p^2$,
the products in Lemma~\ref{bin} give
\[
 d_{s,1}/p\equiv4b_s^2(S_{2s}-S_s-q)\pmod p.
\]
Indeed $\sum_{a=1}^s((a-1/2)^{-1}-a^{-1})=2(S_{2s}-S_s)$,
and squaring the product doubles this logarithmic derivative.
For the common factor, the terms of positive degree $m$ in
$\log C(k)$ contribute multiples of $p^2$ even after summation,
since $m+1-\lfloor\log_p(m+1)\rfloor\ge2$. Thus
$[x]\log e_0(x)\equiv\log C(0)\equiv-2pq\bmod p^2$,
giving $-4q$ after squaring and dividing the linear coefficient by $p$.
The identity $S_h\equiv-2q$ follows by summing
$\binom pi/p\equiv(-1)^{i-1}/i$ for $1\le i<p$.
Indeed the alternating sum of $1/i$ equals
$S_{p-1}-S_h\equiv-S_h$, while the binomial sum is $2q$.
Replacing $i$ by $p-i$ gives $S_{2(h-s)}\equiv S_{2s}$.
Also $\sum_{j=0}^{s-1}1/(h-j)\equiv-2\sum_{j=0}^{s-1}1/(2j+1)
=-2S_{2s}+S_s$, whence
$S_{h-s}\equiv S_h+2S_{2s}-S_s$. Since
$b_s^2\equiv\binom hs^2$, the coefficients of $J$ are opposite
in reflected positions, and $J(1)=0$.

For clarity, work over $\F_p[\delta]/(\delta^2)$ and put
$Q=M+\delta J$. Its coefficient in degree $s$ is the reduction
of $d_s(0)+\delta d_{s,1}/p$. For $1\le s\le h$ the exact relation
$(px+s)^2 d_s(x)=(px+s-1/2)^2 d_{s-1}(x)$ gives
\[
 (s+\delta)^2[z^s]Q=(s-1/2+\delta)^2[z^{s-1}]Q
\]
by retaining the constant and the linear coefficient divided by $p$.
Summing gives
\[
 (\theta_z+\delta)^2 Q=z(\theta_z+1/2+\delta)^2Q.
\]
The endpoint $s=h+1$ uses $(h+1/2+\delta)^2=0$ in this ring.
Around $z=1$, $E(z)\equiv-\sum_{a=1}^{p-1}(1-z)^a/a$,
so $\theta_z E=1+O((1-z)^{p-1})$ modulo $p$. Multiplying $Q$
by $1+\delta E$ therefore shows that $J+EM$ satisfies
$\theta_z^2 y-z(\theta_z+1/2)^2 y=O((1-z)^{p-2})$.
If its first nonzero term at $1$ had degree $1\le a\le h$,
the operator would give leading coefficient $a^2$ times that
coefficient in degree $a-1$, a contradiction. The constant is zero,
so \eqref{van} follows. Multiplication by $(1-z)^h$ now supplies
$(1-z)^p=1-z^p$ in characteristic $p$. This proves \eqref{digrep}.
\end{proof}

\section{Endpoint reduction and the three moments}
We record a uniqueness property that allows pointwise identities to
be used before taking remainders.
\begin{lemma}\label{un}
If $A,D\in\tate$ and $A(n)c_n+D(n)n^2c_{n-1}=0$ for every $n\ge0$,
then $A=D=0$.
\end{lemma}
\begin{proof}
By \eqref{digrep} at $n=0$ and reduction modulo $p$,
$c_{pn+r}\equiv c_r c_n$. Moreover
$c_{p-1}\equiv b_h^3=(-1)^h\bmod p$, since only the central term
in the convolution survives. For $n=p^{2j}m$ with $m>0$ the pair
$(c_n,c_{n-1})$ reduces to $(c_m,c_{m-1})$. For $m=1,2$ the
determinant is $c_1^2-c_2=-5/64$. At $p=5$ instead take $m=1,3$,
using $c_1=3/4,c_2=41/64,c_3=147/256$, which give
$c_1c_2-c_3=-3/32$.
If the analytic pair $(A,x^2D)$ were nonzero, divide by the greatest
common power of $x$. The constant vector is then nonzero. For each
$j$ put the two row vectors at $n=p^{2j}m$ into a matrix. Its inverse
is integral by the determinant test. Applying it to the two equations
shows that the constant vector tends to zero in norm, since the
higher terms at both arguments tend to zero. This is impossible.
\end{proof}

\subsection{Parameter domains and the norm used below}\label{dom}
To keep track of the continuation in the argument we describe the
function rings explicitly. We may estimate norms in $\C_p$, the
completion of an algebraic closure of $\Q_p$. For a finite set $C$ of
integers with pairwise distinct residues and a radius $r\in p^\Q$,
$r\ge1$, put
\[
 \Omega(C,r)=
 \{z\in\C_p:\ |z|_p\le r,\ |z-c|_p\ge r^{-1}\text{ for every }c\in C\}.
\]
A function on this domain will be called analytic if it is a uniform
limit of rational functions in $z$ with poles confined to $C$ and
infinity. We take coefficients in $\Q_p$ unless a scalar extension
is specified. Here a strict neighborhood means that the same formula
defines an analytic function on some $\Omega(C,r)$ with $r>1$.
For instance, geometric series give the inverse of any function
of the form $1+u$ with $\sup |u|_p<1$. We use the analogous
description on closed discs by power series, and on closed annuli
by Laurent series.

We give two elementary facts about these domains. Each function has
a unique expansion
\begin{equation}\label{partial}
 \sum_{k\ge0} a_kz^k+
 \sum_{c\in C}\sum_{k\ge1}\frac{a_{c,k}}{(z-c)^k}
\end{equation}
in which $|a_k|_p r^k$ and $|a_{c,k}|_p r^k$ tend to zero.
Indeed for a finite partial fraction expansion the norm is the
maximum of these weighted coefficients. For $r>1$ the inner circle
$|z-c|_p=r^{-1}$ detects the negative powers there, as all other
terms expand in nonnegative powers of $z-c$. The outer circle
$|z|_p=r$ detects the polynomial part since all the fractions expand
in strictly negative powers of $z$. On each circle the supremum of
a convergent Laurent series is the largest norm of its terms. To see
this, rescale the variable to radius one and the largest coefficient
to norm one. The reduction is a nonzero Laurent polynomial and has
a nonroot in the infinite residue field. At $r=1$ the same reasoning
applies directly to the rational function by uniqueness of partial
fractions after reduction. Passing to limits of the finite expansions
proves \eqref{partial}. Differentiation is bounded by $r$ in this norm
as is seen on each term.

First, restriction to $\Omega(C,1)$ is injective. More generally
one may remove extra residue discs with distinct centres at radius
one and still test equality there, since the reduced rational function
can be evaluated away from any finite set. Second, if a function
extends across the disc $|z-c|_p<1$, meaning that on the overlap
$r^{-1}<|z-c|_p<1$ it agrees with a power series convergent on the
whole disc, then all $a_{c,k}$ vanish by Laurent uniqueness.
If this holds at all the finite punctures, only the series in
nonnegative powers of $z$ survives. If the latter is regular at
infinity as well, its positive powers vanish by the same argument
in $1/z$. We shall apply this last assertion to selected entries of
a matrix.

\subsection{Division of pairs and the boundary term}
When parameters are taken in a complete extension of $\Q_p$, we
extend the coefficient ring of $\tate$ to its valuation ring and
use the same norm. For a parameter $t$ with $|t|_p\le1$ and $|1-t|_p=1$ define on pairs
$U,V\in\tate$ the operator
\begin{align*}
 K_t(U,V)_1&=x^3U-t(x+1/2)\{R(x)U(x+1)+(x+1)V(x+1)\},\\
 K_t(U,V)_2&=V+t(x+1/2)U(x+1).
\end{align*}
We interpret a pair $g=(A,D)$ at $n$ as
\[
 [g]_{t,n}=b_nt^n(A(n)c_n+D(n)n^2c_{n-1}).
\]
By \eqref{rec},
\begin{equation}\label{bdry}
 [K_t(U,V)]_{t,n}=J_{t,n}-J_{t,n+1},\quad
 J_{t,n}=b_nt^n n^2(nU(n)c_n+V(n)c_{n-1}).
\end{equation}
Indeed $b_{n+1}(n+1)=b_n(n+1/2)$ and the other two factors
$n+1$ are absorbed by \eqref{rec}.

\begin{lemma}\label{div}
Every $g$ has a unique decomposition
$g=(a_0+a_1x+a_2x^2,0)+K_t(U,V)$, with all output norms bounded
by the input norm. Write $\res_t(g)=(a_0,a_1,a_2)$.
\end{lemma}
\begin{proof}
Subtract $K_t(0,D)$ and eliminate the second coordinate thereafter
by taking $V=-t(x+1/2)U(x+1)$. The scalar operator on $U$ becomes
\[
 x^3U-t(x+1/2)R(x)U(x+1)
 +t^2(x+1/2)(x+1)(x+3/2)U(x+2).
\]
It raises polynomial degree by three with leading multiplier
$(1-t)^2$. Successive divisions by this unit preserve the bound,
so polynomial division is bounded. Polynomials are dense by
truncation. The map in the other direction is bounded too, since
$x\mapsto x+1$ preserves integrality termwise. Thus division
extends by continuity and its two inverse
identities persist. For an overconvergent input the construction
is also analytic on a strict neighborhood of the indicated parameter
domain. Indeed on $|t|_p,|1-t|_p^{-1}\le\rho$ with $\rho>1$
each scalar elimination increases the norm by at most $\rho^4$.
Indeed the inverse leading coefficient costs at most $\rho^2$,
and applying the scalar operator to the cancelling monomial costs
at most another $\rho^2$, since shifted integral monomials have
norm one. For a pair of degree $d$ the initial subtraction costs at
most $\rho$ and leaves degree at most $d+2$. The scalar reductions
therefore require at most $d$ eliminations. Recovering the second
component $V=D-t(x+1/2)U(x+1)$ costs at most $\rho$.
The total cost per input monomial is at most $\rho^{4d+2}$.
Taking $\rho$ sufficiently near one makes the resulting series
converge uniformly against exponential coefficient decay.
\end{proof}

Put
\[
 L_t(X)=X^3-t(X+1/2)R(X)+t^2(X+1/2)(X+1)(X+3/2).
\]
Let $M(t)$ have first rows $(0,1,0),(0,0,1)$ and last row the
coefficients of $X^3-L_t(X)/(1-t)^2$ in ascending powers.
The scalar operator above sends $1$ to $L_t(x)$. For analytic
families of pairs, with $\theta_t=t\partial_t$, we have
\begin{equation}\label{conn}
 \res_t((\theta_t+x)g)=\theta_t\res_t(g)+\res_t(g)M(t).
\end{equation}
Indeed $\theta_t+x$ commutes with $K_t$, since the derivative of
$t$ accounts for the shift by one. Apply this to the decomposition
and reduce the cubic term by $L_t$. In particular
$\operatorname{tr}M(t)=3t/(1-t)$.

For a scalar polynomial $f$ set
\[
 T_t f=\sum_{r=0}^{p-1}t^r e_r(x)f(px+r)(A_r(x),D_r(x)).
\]
Then $[T_t f]_{t^p,n}=\sum_{r<p}[(f,0)]_{t,pn+r}$, by
\eqref{digrep}. We next prove the identity
\begin{equation}\label{killed}
 \res_{t^p}(T_t L_t)=0.
\end{equation}
Indeed $(L_t,0)=K_t(1,-t(x+1/2))$. So its block is the difference
of the endpoints \eqref{bdry} at $pn,p(n+1)$. For $n\ge1$,
\[
 c_{pn-1}=-n^2D_{p-1}(n-1)c_n+
 \{A_{p-1}(n-1)+R(n-1)D_{p-1}(n-1)\}c_{n-1},
\]
by using \eqref{rec} once. Write $D_-=D_{p-1}(x-1)$ and
$A_-=A_{p-1}(x-1)+R(x-1)D_-$. Substitution shows that
the first endpoint is $J_{t^p,n}$ with
\begin{align*}
 U&=p^2 e_0\{pA_0+t(px+1/2)xD_-\},\\
 V&=p^2 e_0\{px^3D_0-t(px+1/2)A_-\}.
\end{align*}
Both endpoints at zero vanish automatically. Consequently
$T_t L_t=K_{t^p}(U,V)$ by Lemma~\ref{un}, first for nonzero $t$
and then identically by polynomial dependence on $t$.
This proves \eqref{killed}.

Define the matrix $\Phi(t)$ with rows $\res_{t^p}(T_t x^i)$,
$i=0,1,2$. By Lemma~\ref{div} its entries are overconvergent
on the complement of the residue discs of $1,\infty$. For
$t^p$ in place of $t$ the same norm argument applies, shrinking
the neighborhood as follows. On $\Omega(\{1\},r)$ the difference
$(1-t^p)/(1-t)^p-1$ has norm at most $p^{-1}r^{2p}$ by the
binomial theorem. Choose $r$ near one so this bound is strictly
less than one and $r^p$ is within the radius allowed for division.
The reciprocal now exists by geometric expansion, and
$|t^p|_p,|1-t^p|_p^{-1}\le r^p$. From
$(\theta_t+px)T_t x^i=T_t x^{i+1}$, \eqref{conn}
and \eqref{killed} we obtain
\begin{equation}\label{horiz}
 \theta_t\Phi=M(t)\Phi-p\Phi M(t^p),\qquad
 \det\Phi=p^3\left(\frac{1-t^p}{1-t}\right)^3 .
\end{equation}
To spell out the last row of the matrix equation, write
$L_t(X)=(1-t)^2(X^3-\sum_{j=0}^2m_j(t)X^j)$. Then
\eqref{killed} gives
\[
 \res_{t^p}(T_t x^3)=\sum_{j=0}^2 m_j(t)\res_{t^p}(T_t x^j).
\]
In differentiating a remainder at $t^p$, the operator $\theta_t$ is
$p\theta_{t^p}$ on the parameter alone. Thus the term from changing
the target basis is $p\Phi(t)M(t^p)$, and moving it to the right
gives the indicated minus sign. The other two rows use the exact
shifts from degree zero to one and from one to two.

For the determinant, $\res_0$ takes the first three coefficients of
the first coordinate, since $K_0(U,V)=(x^3 U,V)$. At $t=0$ only
$r=0$ survives and $e_0(0)A_0(0)=1$, giving a triangular matrix
with diagonal $1,p,p^2$. For $\Delta=\det\Phi$,
\[
 \frac{\theta_t\Delta}{\Delta}
   =\frac{3t}{1-t}-\frac{3pt^p}{1-t^p}
   =\frac{\theta_t((1-t^p)^3/(1-t)^3)}{(1-t^p)^3/(1-t)^3}.
\]
First the initial value gives the determinant near zero by Taylor
expansion. To pass to the full domain, divide $\Delta$ by
$((1-t^p)/(1-t))^3$, whose inverse was just constructed.
The derivative of the quotient vanishes everywhere, as the
identity for $\theta_t\Delta$ also follows without division by
$\Delta$ by multilinearity in the rows. By \eqref{partial} the
only functions on this domain with zero derivative are constants.
Thus the formula holds throughout.

\section{A quadratic transformation and the distinguished line}
The comparison needed here can be made entirely with differential
equations. A reflection after a quadratic substitution will determine
three lines at $w=-1/3$. We keep track of the scalar in this
comparison by means of a quadratic form and a determinant.

\subsection{The symmetric square and its transport}
Over $\Q_p(t)$ take a two-dimensional space with basis $\eta,e$
and a derivative $\nabla$ extending $\theta_t$ by the product rule.
Put $a=t/(1-t)$, $b=3a/16$ and set
\begin{equation}\label{gauss}
 \nabla\eta=e,\qquad \nabla e=ae+b\eta.
\end{equation}
In its symmetric square use the ordered basis
\[
 y=\eta^2,\qquad \nabla y=2\eta e,\qquad
 \nabla^2y=2e^2+2a\eta e+2b\eta^2.
\]
The change of basis from the three monomials has determinant four.
On differentiating once more and eliminating the monomials we get
\[
 \nabla^3 y=3a\nabla^2 y+(\theta_t a-2a^2+4b)\nabla y
 +(2\theta_t b-4ab)y .
\]
Since $\theta_t a=a+a^2$, the three coefficients, in reverse
order, are precisely the last row of $M(t)$. Thus a coordinate
row $u$ is horizontal, meaning its vector has derivative zero,
when $\theta_t u=-uM(t)$. By \eqref{horiz}, $u\Phi(t)$ is then
horizontal for the system pulled back by $t\mapsto t^p$.

Let $\mathcal P(v,t)$ be the matrix taking a horizontal row at $v$
to its value at $t$ near $v$. We call a parameter $v$ good if
$|v|_p=|1-v|_p=1$, allowing a complete extension of $\Q_p$.
For good $v$ and $|v-t|_p\le p^{-1}$ we have
\begin{equation}\label{transport}
 \res_t\big((v/t)^x g\big)=\res_v(g)\mathcal P(v,t)
\end{equation}
for every fixed overconvergent pair $g$. Indeed
$(v/t)^x=\exp(x\log(v/t))$ has coefficients of valuation at least
$j-\vp(j!)$ in degree $j$. The input on the left is killed by
$\theta_t+x$. By \eqref{conn} its remainder is horizontal and has
the required initial value. Taking $g=(x^i,0)$ for $0\le i\le2$
constructs the three rows of the matrix itself. Uniqueness follows
by comparing Taylor coefficients at $v$. 

The dependence on both endpoints deserves attention. For a
nonzero ratio $v/t$ sufficiently close to one, put $q(x)=(v/t)^x$.
Since $q(x+1)=(v/t)q(x)$, direct substitution gives
\[
 K_t(qU,qV)=q K_v(U,V).
\]
In particular $\res_t(q(L_v,0))=0$, where the first coordinate
is the polynomial $L_v(x)$. On differentiating the three defining
rows $\res_t(q(x)(x^i,0))$ with respect to $v$, multiplication
by $x$ raises the index by one. In the last row the cubic term
reduces by $L_v$ by the displayed identity. Differentiating with
respect to $t$ uses \eqref{conn} as above. Thus
\begin{equation}\label{bothends}
 \theta_v\mathcal P=M(v)\mathcal P,\qquad
 \theta_t\mathcal P=-\mathcal P M(t).
\end{equation}
In particular, after substituting two analytic arguments $v(s),t(s)$,
the ordinary derivative of $\mathcal P(v(s),t(s))$ is
\[
 \frac{v'(s)}{v(s)}M(v(s))\mathcal P
 -\frac{t'(s)}{t(s)}\mathcal P M(t(s)).
\]
This is precisely the equation for a horizontal map between the
two pullbacks in the row convention.

Here are explicit bounds for the manipulations. Fix
$1/(p-1)<\delta<1$. If $|v/t-1|_p\le p^{-\delta}$, then
$|\log(v/t)|_p\le p^{-\delta}$ since
$\vp(j)\le(j-1)/(p-1)$ for $j\ge1$. The degree-$j$ coefficient
of $q$ has valuation at least
$j\delta-\vp(j!)\ge j(\delta-1/(p-1))$.
By Lemma~\ref{div} division for the three rows is uniformly
convergent if $|t|_p,|1-t|_p^{-1}\le R$ for $R>1$ satisfying
$R^4<p^{\delta-1/(p-1)}$. Indeed, apart from a fixed power of
$R$ for the initial degree $i\le2$, the degree-$j$ term costs at
most $R^{4j}$. The same estimates hold in the coefficient norms
of analytic functions. They justify each differentiation above,
either termwise on smaller discs or in the norm of \S\ref{dom}.

For a vector $u=A\eta^2+B\eta e+C e^2$ define
\[
 \mathcal D_t(u)=\frac{B^2-4AC}{(1-t)^2}.
\]
A two-dimensional linear substitution of determinant $d$ multiplies
$B^2-4AC$ by $d^2$. This follows by taking the determinant of
the symmetric coefficient matrix with diagonal $A,C$ and
off-diagonal entry $B/2$. The trace of \eqref{gauss} is $a$.
Hence its row transport has determinant $(1-t)/(1-v)$, the
solution of $\theta_t D=-aD$, $D(v)=1$. The determinant of
the induced symmetric square is the cube of that determinant,
as seen first for a triangular matrix. Since the basis change
has constant determinant, we obtain
\begin{equation}\label{normP}
 \mathcal D_t(u\mathcal P(v,t))=\mathcal D_v(u),\qquad
 \det\mathcal P(v,t)=\left(\frac{1-t}{1-v}\right)^3.
\end{equation}
These identities follow locally at $v$ and hence throughout the
convergence disc by power series.

\subsection{Reflection of the Legendre equation}
Set $f(s)=((1-s)/(1+s))^2$. In this subsection a prime on a function denotes differentiation
with respect to $s$. Write
\[
 \alpha_s=\frac1{2(1+s)},\qquad \beta_s=\frac{f'(s)}{f(s)}
 =\frac{-4}{1-s^2},\qquad A_s=\frac{f(s)}{1-f(s)}.
\]
Here $\eta,e$ are pulled back to $t=f(s)$, so $\eta'=\beta_se$ and
$e'=\beta_s A_s(e+3\eta/16)$. Temporarily adjoining a square root,
put $\mu_s=(1+s)^{-1/2}\eta$. Differentiation gives
\begin{align*}
 (1+s)^{1/2}\mu'_s&=\beta_s e-\alpha_s\eta,\\
 (1+s)^{1/2}\mu''_s
 &=(\beta_s'-2\alpha_s\beta_s+\beta_s^2 A_s)e\\
 &\quad +(\alpha_s^2-\alpha_s'+3\beta_s^2 A_s/16)\eta.
\end{align*}
Substitute $A_s=(1-s)^2/(4s)$. The first coefficient on the
right of the second line is $-(1-2s)\beta_s/(s(1-s))$ and the second
is $((1-2s)\alpha_s+1/4)/(s(1-s))$. Hence
\[
 s(1-s)\mu_s''+(1-2s)\mu_s'-\mu_s/4=0 .
\]
This equation is unchanged by reflection $s\mapsto1-s$.
If a tilde denotes the basis at $f(1-s)$, the horizontal substitution
sending $\mu_s$ to $\mu_{1-s}$ sends its first derivative to
$-\mu'_{1-s}$, with the latter derivative taken before evaluation.
Solving for the original generators gives
\[
 \eta\longmapsto r_s\widetilde\eta,\qquad
 e\longmapsto r_s(\kappa_s\widetilde\eta+\delta_s\widetilde e),\qquad
 \begin{aligned}
 r_s^2&=\frac{1+s}{2-s},\\
 \kappa_s&=\frac{\alpha_s+\alpha_{1-s}}{\beta_s},&
 \delta_s&=-\frac{\beta_{1-s}}{\beta_s}.
 \end{aligned}
\]
Here $\kappa_s,\delta_s$ are rational functions local to this substitution.
Write $H(s)$ for its symmetric square in the cyclic bases.
Only $r_s^2$ occurs, so $H(s)$ is rational and independent of
the square root. Since $\delta_s=-(1-s^2)/(s(2-s))$, we have
\[
 r_s^2\delta_s=-\frac{1-f(1-s)}{1-f(s)},\qquad
 \det H(s)=(r_s^2\delta_s)^3.
\]
In particular $H(s)$ preserves the normalized form $\mathcal D$
between these two fibres.

\subsection{A direct uniqueness argument for the two comparisons}\label{unique}
We give a proof for these particular systems so that the comparison
does not require a general irreducibility or continuation theorem.
For the broader Frobenius uniqueness principle see
Kedlaya~\cite[Definition~2.3.3 and Lemma~2.3.6]{Ked}. The key point
here is to control an endomorphism on the annuli at the deleted
points. We first treat the two ordinary points that occur because
of the reflection.

\begin{lemma}\label{goodframe}
For a good centre $\alpha$ there is an invertible matrix of
horizontal rows of the cyclic system on $|t-\alpha|_p<1$.
\end{lemma}
\begin{proof}
On $|t-\alpha|_p\le p^{-1}$ the required matrix is
$\mathcal P(\alpha,t)$ by \eqref{transport} and \eqref{normP}.
For $0<r<1$ the power map on the closed disc of radius $r$
about $\alpha$ has image in the disc of radius
$\max\{r/p,r^p\}$ about $\alpha^p$. This follows by expanding
$(\alpha+(t-\alpha))^p$. All iterated centres remain good and
the radii eventually fall below $p^{-1}$. Indeed, until $r^p\le r/p$
they are successive $p$th powers of the initial radius, and then
they decrease by a factor $p$ at each step. Pull back a frame $Y$
from the last disc, one step at a time, by
\[
 Y(t^p)\Phi(t)^{-1}.
\]
The determinant in \eqref{horiz} never vanishes on these discs.
The chain rule and the first identity of \eqref{horiz} give
\[
 \theta_t\!\left(Y(t^p)\Phi(t)^{-1}\right)
  =-Y(t^p)\Phi(t)^{-1}M(t).
\]
Normalize each frame to the identity at $\alpha$ by a constant
left factor. Its Taylor coefficients are determined successively
by the equation there, so the frames agree on all overlaps.
This construction uses only the matrix from the digit calculation.
\end{proof}

Let $C_s=\{0,1,-1,2\}$ and $C_t=\{0,1\}$. By a horizontal
endomorphism we mean a matrix acting on rows and carrying
horizontal rows into horizontal rows, or equivalently a solution
$E'=NE-EN$ when the rows satisfy $u'=-uN$.
\begin{lemma}\label{comp}
Every horizontal endomorphism of the pullback by $f$ with entries
analytic on $\Omega(C_s,r)$ for some $r>1$ is a constant scalar.
The same assertion holds for the original cyclic system on
$\Omega(C_t,r)$.
\end{lemma}
\begin{proof}
\emph{Step 1. A basis with two finite singularities.}
Put $\lambda_0=s(1-s)$, $\mu=\mu_s$ and $\rho=\lambda_0\mu'_s$.
The Legendre equation gives
$\mu'=\rho/\lambda_0$ and $\rho'=\mu/4$.
In the ordered basis $(\mu^2,\mu\rho,\rho^2)$ the derivative matrix
is therefore
\begin{equation}\label{legN}
 N=\begin{pmatrix}
 0&2/\lambda_0&0\\
 1/4&0&1/\lambda_0\\
 0&1/2&0
 \end{pmatrix}.
\end{equation}
The change of generators from $(\eta,e)$ is
\[
 (1+s)^{-1/2}\begin{pmatrix}1&0\\
 -\lambda_0 \alpha_s&\lambda_0 \beta_s
 \end{pmatrix}.
\]
On symmetric squares this change is rational. It and its inverse
have poles only at deleted points, since $\lambda_0 \beta_s=-4s/(1+s)$.
The change from the monomials to the cyclic basis also has this
property. Thus the matrix $E$ in the new basis still has analytic
entries on our domain, with $E'=NE-EN$.
For a basis change given by a left factor $B$ on the column of
generators the endomorphism matrix changes to $BEB^{-1}$,
as follows by writing the same row in both bases.

At $s=2$ the map $f$ carries the open unit disc into the disc
about $1/9$. The latter centre is good for each $p>3$,
since $1-1/9=8/9$. Both basis changes are nonsingular on the
disc about $2$. Pulling back the frame of Lemma~\ref{goodframe}
therefore gives a horizontal frame $Y$ in the new basis.
On the overlap annulus the derivative of $YEY^{-1}$ is zero.
An analytic function with derivative zero on an annulus is constant
by Laurent expansion in characteristic zero. Hence $E$ extends
to the full disc by conjugating a constant matrix by the frame.
At $s=-1$ the substitution $s\mapsto1-s$ reduces to the same disc
about $2$. In the new basis this reflection has the constant
matrix $\operatorname{diag}(1,-1,1)$, since the derivative changes
sign. The same argument gives the extension at $-1$.

\smallskip\noindent
\emph{Step 2. Local solutions at zero and one.}
Write $\ell(x)=x(1-x)$ and use the series $F(x)=\sum b_n^2x^n$
of Section~3. On $|x|_p<1$ its constant term one and integral
coefficients give $|F(x)|_p=1$. Its differential equation is
$(\ell F')'=F/4$. Define $g$ by
\[
 \frac{1}{(1-x)F(x)^2}=1+\sum_{j\ge1}d_jx^j,\qquad
 g(x)=\sum_{j\ge1}\frac{d_j}{j}x^j .
\]
Here $d_j\in\ZZ$ and $g$ converges on the open unit disc since
$\vp(j)\le\log_p j$. In the following calculation $\log x$ denotes
a formal symbol with derivative $1/x$. Set
$L=\log x+g(x)$, so $L'=1/(\ell F^2)$. The function $FL$ formally
satisfies the same equation as $F$, because
\[
 (\ell(FL)')'-FL/4=(\ell F^2 L')'/F=0.
\]
The two columns of the resulting solution matrix factor as
\[
 \begin{pmatrix}F&FL\\ \ell F'&\ell(FL)'\end{pmatrix}
  =B(x)(I+J_0\log x),\qquad
 B(x)=\begin{pmatrix}F&Fg\\ \ell F'&\ell F'g+1/F\end{pmatrix},
 \quad J_0=\begin{pmatrix}0&1\\0&0\end{pmatrix}.
\]
In particular $\det B=1$, and $B$ and its inverse are analytic
on the open unit disc. Only the matrix $B$ and the identity from
differentiating the factorization will be used on annuli.

For a two by two matrix $U$, let $S(U)$ denote the matrix sending
$(u^2,uv,v^2)^{\rm t}$ to the column of the same three monomials
in the entries of $U(u,v)^{\rm t}$. Then
\[
 S(I+zJ_0)=I+zJ+z^2J^2/2,\qquad
 J=\begin{pmatrix}0&2&0\\0&0&1\\0&0&0\end{pmatrix}.
\]
At $s=x$ put $B_0=S(B(x))$. The preceding factorization gives
$x B_0'=xN B_0-B_0 J$. Therefore the matrix $D=B_0^{-1}E B_0$
on $r^{-1}<|x|_p<1$ satisfies
\begin{equation}\label{ad}
 xD'=JD-DJ .
\end{equation}
Write $D=\sum_{k\in\Z} D_k x^k$. For $\mathcal A(V)=JV-VJ$
we get $(kI-\mathcal A)D_k=0$. The operator $\mathcal A^5$ is zero:
each term is a multiple of $J^iVJ^{5-i}$ with at least one exponent
at least three. For $k\ne0$ the inverse of $kI-\mathcal A$ is
$\sum_{j=0}^4\mathcal A^j/k^{j+1}$. Thus $D$ is constant and
$E=B_0 D B_0^{-1}$ extends across $s=0$. At $s=1$ take $x=1-s$,
replacing $B$ by $\operatorname{diag}(1,-1)B$ because
$\rho=-\ell(x)\partial_x\mu$. This proves regularity at $1$ as well.

\smallskip\noindent
\emph{Step 3. The degree restriction at infinity.}
Take $x=1/s$. For a scalar function $u(x)$ put
$\mu(s)=x^{1/2}u(x)$ formally. The identity
$\partial_s=-x^2\partial_x$ gives
\[
 \rho=s(1-s)\partial_s\mu=
 x^{-1/2}\big((1-x)u/2+\ell(x)u'\big),\qquad
 \partial_s\rho-\mu/4=-x^{3/2}\big((\ell u')'-u/4\big).
\]
Thus for the pair $(\mu,x\rho)$ the change from $(u,\ell u')$
is $x^{1/2}B_\infty$, where
\[
 B_\infty=\begin{pmatrix}1&0\\(1-x)/2&1\end{pmatrix}.
\]
Taking symmetric squares makes the factor $x^{1/2}$ into $x$.
Let $D_x=\operatorname{diag}(1,x,x^2)$ and $B_1=S(B_\infty B)$.
For the basis rescaled by $D_x$ we have a formal solution matrix
$xB_1(I+J\log x+J^2(\log x)^2/2)$.
Hence $B_1^{-1}D_x E(1/x)D_x^{-1}B_1$ again satisfies \eqref{ad}.
Indeed $x\partial_x$ applied to the extra factor $x$ adds the
identity to $J$, which does not affect the commutator. By the
same Laurent argument $D_x E(1/x)D_x^{-1}$ is regular at $x=0$.

Index rows and columns by $0,1,2$. We have proved that
$x^{i-j} E_{ij}(1/x)$ is regular there. Step~1 and Step~2
eliminate every finite principal part in \eqref{partial}. It follows
that $E_{ij}(s)$ is a polynomial of degree at most $i-j$, interpreted
as zero when $i<j$. In particular the diagonal entries are constant.
Write
\[
 E=\begin{pmatrix}a&0&0\\ b&c&0\\ d&e&g\end{pmatrix}.
\]
In $E'=NE-EN$ the two entries immediately above the diagonal give
$0=2(c-a)/\lambda_0=(g-c)/\lambda_0$. The first and last diagonal
entries then give $0=2b/\lambda_0=-e/\lambda_0$. Finally the entry
$(1,0)$ gives $0=b'=(a-c)/4+d/\lambda_0$, so $d=0$.
This proves the assertion on the $s$-line.

\smallskip\noindent
\emph{Step 4. Descent to the original parameter.}
An endomorphism in the $t$-variable pulls back to one on
$\Omega(C_s,r')$ for $r'>1$ sufficiently close to one. Indeed
$|f(s)|_p,|f(s)|_p^{-1}\le (r')^4$ and
$|1-f(s)|_p^{-1}\le(r')^3$ there, since $1-f(s)=4s/(1+s)^2$.
One may therefore substitute into \eqref{partial}.
The pullback is scalar by Step~3. Every good $t\in\C_p$ has a
preimage on $\Omega(C_s,1)$. Choose $z^2=t$ and put
$s=(1-z)/(1+z)$. Both $1-z$ and $1+z$ are units, as their product
is $1-t$. Hence $s$ and $1\pm s$ are units. The other preimage
is $1/s$, and the two cannot both reduce to $2$ since $4\ne1$
modulo $p$. The same scalar works at every good $t$. Injectivity
of restriction in \S\ref{dom} gives the assertion throughout.
In particular no comparison of local constants at different
residue classes is needed. The degree argument on the $s$-line
has already given one constant matrix in the partial fraction ring.
The scalar belongs to $\Q_p$ by evaluating at $t=2$, or at $s=3$
for the first assertion, when the coefficients are in $\Q_p$.
\end{proof}

\subsection{Normalization of the quadratic form}
\begin{lemma}\label{scale}
For every good $t$ we have
$\mathcal D_{t^p}(u\Phi(t))=p^2\mathcal D_t(u)$.
\end{lemma}
\begin{proof}
Let $\langle u,v\rangle_t$ denote the polarization
$(\mathcal D_t(u+v)-\mathcal D_t(u)-\mathcal D_t(v))/2$.
It is nondegenerate and horizontal by \eqref{normP}.
Define the adjoint $\Phi^\dagger$ by
$\langle u\Phi,v\rangle_{t^p}=\langle u,v\Phi^\dagger\rangle_t$.
The adjoint is horizontal, as is seen by differentiating this
identity for horizontal $u,v$. It is invertible and defined on a
strict neighborhood by the rational formulas for the pairings
and \eqref{horiz}. Their composition $\Phi\Phi^\dagger$ is a horizontal
endomorphism at $t$. Lemma~\ref{comp} on the $t$-line implies
that this composition is scalar, so $\Phi^\dagger$ is a
constant multiple of $\Phi^{-1}$. Hence the
asserted equality holds with a constant in place of $p^2$.
Both quadratic expressions in cyclic coordinates are analytic on
$\Omega(\{1\},1)$, including zero, since the cyclic change of basis
is regular and has determinant four there. By restriction to the
good locus and \S\ref{dom} the equality holds at zero as well.
In the cyclic basis $\Phi(0)$ is upper triangular with diagonal
$1,p,p^2$. At zero the row $(0,1,0)$ is $2\eta e$ and its image
is $2p\eta e$ plus a multiple of $e^2$. The two quadratic values
are therefore $4$ and $4p^2$, determining the constant.
\end{proof}

\subsection{Comparison of the two transports}
\begin{proposition}\label{reflect}
For $s$ outside the residue discs of $0,1,-1,2,\infty$ set
\begin{align*}
 \mathcal F(s)&=\Phi(f(s))\mathcal P(f(s)^p,f(s^p)),\\
 \mathcal G(s)&=H(s)\Phi(f(1-s))
 \mathcal P(f(1-s)^p,f(1-s^p))H(s^p)^{-1}.
\end{align*}
Then $\mathcal F(s)=\mathcal G(s)$.
\end{proposition}
\begin{proof}
We now verify both the domains and horizontality of these maps.
Write $g(s)=f(s)$ or $f(1-s)$. Thus $g=(m/n)^2$ for the linear
pairs $(m,n)=(1-s,1+s)$ and $(s,2-s)$ respectively. In either case
the endpoints of the transport are
$v=g(s)^p$ and $t=g(s^p)$. In particular the second transport
ends at $f(1-s^p)$, which allows $H(s^p)^{-1}$ to return to $f(s^p)$.
No identity between $1-s^p$ and $(1-s)^p$ in characteristic zero
is used.

Take $s\in\Omega(C_s,r)$ and $r>1$ sufficiently near one.
For each linear factor $l$ among $s,1-s,1+s,2-s$ we have
\[
 r^{-1}\le |l(s)|_p\le r,\qquad
 |l(s)^p-l(s^p)|_p\le p^{-1}r^p.
\]
The second bound follows from coefficientwise reduction modulo $p$.
Choose $r$ so $p^{-1}r^{2p}<1$. Then $|l(s^p)|_p=|l(s)|_p^p$
and $1/l(s^p)$ is analytic by a geometric series with leading
term $1/l(s)^p$. As a result
\[
 \left|\frac vt-1\right|_p=
 \left|\left(\frac{m(s)^p}{m(s^p)}
        \frac{n(s^p)}{n(s)^p}\right)^2-1\right|_p
 \le p^{-1}r^{2p}.
\]
Both ratios inside the square differ from one by at most this
quantity. Also $|v|_p,|t|_p\le r^{4p}$ and
$|1-t|_p^{-1}\le r^{3p}$, by the formulas for $1-f(s)$ and
$1-f(1-s)$. We may impose $p^{-1}r^{2p}<p^{-\delta}$ and
$r^{4p}<R$ with the constants following \eqref{bothends}.
This proves simultaneous convergence on the enlarged domain.
The same bounds before taking $p$th powers place both $g(s)$
in the domain of $\Phi$ after decreasing $r$ if needed.
The matrix $H$ and its inverse have poles only at the punctures,
and the same estimates apply to their substitution at $s^p$.
All determinants in the compositions are invertible there by
\eqref{horiz}, \eqref{normP} and the displayed formula for
$\det H$. The identities for $\mathcal P$ extend from the good
locus by the injectivity in \S\ref{dom}.

For an argument $z=z(s)$ put $N_z=(z'/z)M(z)$.
The matrices evaluated at the moving endpoints are analytic in
one parameter $s$. On the good locus the endpoint derivative
identities apply on small discs, since there $|v/t-1|_p\le p^{-1}$.
The resulting equations extend to the enlarged domain by
injectivity of restriction, with the derivative on that domain
bounded as in \S\ref{dom}. A horizontal matrix from $z_1$ to $z_2$ satisfies
$B'=N_{z_1}B-BN_{z_2}$. Equations \eqref{horiz} and
\eqref{bothends} give this equation for the first two factors
in $\mathcal F$. The reflection and its inverse satisfy it by
the Legendre equation. Differentiating a product cancels the
two terms at each intermediate endpoint. Both $\mathcal F$ and
$\mathcal G$ are therefore horizontal from $f(s)$ to $f(s^p)$.
In particular $\mathcal G\mathcal F^{-1}$ is a horizontal
endomorphism at $f(s)$, to which Lemma~\ref{comp} applies.

Write $\mathcal G=C\mathcal F$ for a constant $C\in\Q_p^\times$.
By \eqref{horiz}, \eqref{normP} and the two reflection determinants,
\[
 \det\mathcal F=\det\mathcal G
 =p^3\left(\frac{1-f(s^p)}{1-f(s)}\right)^3.
\]
Indeed each intermediate factor $1-t$ cancels with the next
denominator, and the two minus signs in $\mathcal G$ cancel.
Thus $C^3=1$. By the invariance of the form under $H$ and the
transport, and by Lemma~\ref{scale}, both maps multiply the normalized
quadratic form by $p^2$, so $C^2=1$. Hence $C=1$.
\end{proof}

\subsection{The special fibre}
Set $\Psi=\Phi(w)\mathcal P(w^p,w)$, where $w=-1/3$.
By \eqref{normP}, \eqref{horiz} and Lemma~\ref{scale},
$\det\Psi=p^3$ and $\mathcal D_w(u\Psi)=p^2\mathcal D_w(u)$.

\begin{lemma}\label{eigen}
For $\lambda=(1,4,0)$ we have $\lambda\Psi=\varepsilon p\lambda$.
\end{lemma}
\begin{proof}
Choose $\xi$ with $\xi^2-\xi+1=0$ in an unramified extension
of $\Q_p$. Its discriminant is $-3$, a unit, and its roots are
primitive sixth roots of unity. Thus $\xi^p=\xi$ for $p\equiv1\bmod3$
and $\xi^p=1-\xi$ for $p\equiv2\bmod3$. Substitution of
$0,1,-1,2$ in the polynomial gives $1,1,3,3$, respectively.
Both roots are therefore in the domain of Proposition~\ref{reflect}.
As $(1-\xi)^2=-\xi$ and $(1+\xi)^2=3\xi$,
$f(\xi)=f(1-\xi)=w$. In detail, both starting points $f(\xi)^p,f(1-\xi)^p$ are $w^p$.
The targets $f(\xi^p),f(1-\xi^p)$ both equal $w$, even if the two
roots are exchanged. As $w\in\ZZ$ and $w^p\equiv w\bmod p$, these
arguments satisfy \eqref{transport}. The two transports now have
the same endpoints,
and the proposition reads
\begin{equation}\label{intertwine}
 H(\xi)\Psi=\Psi H(\xi^p).
\end{equation}
For either root $s$ substitution of $s^2=s-1$ gives
\[
 \delta_s=s-1,\qquad \kappa_s=(\delta_s-1)/8,\qquad r_s^2\delta_s=-1.
\]
In particular $\delta_s^2+\delta_s+1=0$. The rank two substitution therefore
has eigenvectors $\eta$ and $\nu=\eta+8e$ with eigenvalues $r_s$
and $r_s\delta_s$, since $1+8\kappa_s=\delta_s$. On
$\eta^2,\eta\nu,\nu^2$ the eigenvalues of $H(s)$ are, in order,
\[
 -\delta_s^{-1},\qquad -1,\qquad -\delta_s .
\]
They are distinct and $\delta_{1-s}=\delta_s^{-1}$. It follows from
\eqref{intertwine} that $\Psi$ preserves the middle line and
preserves the two outer lines for $\varepsilon=1$ or interchanges
them for $\varepsilon=-1$. The middle vector
$\eta\nu=\eta^2+4\nabla(\eta^2)$ is the desired row.

Write $\gamma$ for its multiplier and $A,B$ for the multipliers
taking the two outer vectors to their respective images in this
basis. Since $\langle\eta^2,\nu^2\rangle_w=-128/(1-w)^2\ne0$,
the polarization identity gives $AB=p^2$ in either permutation.
Taking determinants now gives $p^3=\varepsilon\gamma AB$, whence
$\gamma=\varepsilon p$.
\end{proof}

\section{Proof of the two divisibilities}\label{endproof}
\subsection{All truncation lengths}
Put $\gamma=\varepsilon p$, $f_0(x)=1+4x$ and $g=(w^{p-1})^x T_w f_0$. The change of parameter
in \eqref{transport} and Lemma~\ref{eigen} give
$\res_w(g)=\lambda\Psi=\gamma\lambda$. By
Proposition~\ref{dig} and Lemma~\ref{bin}, $g$ modulo $p^2\tate^2$
is a pair $(a+bx,0)$. In fact each of $e_r,A_r,f_0(px+r)$
and $(w^{p-1})^x$ has linear coefficient divisible by $p$ and
all higher coefficients divisible by $p^2$. The low degree pair
$(a+bx,0)$ has zero quotient under division. By linearity the
quotient for $g$ is the quotient for $g-(a+bx,0)$, whose norm
is at most $p^{-2}$. Hence Lemma~\ref{div}
yields
\[
 g=(\gamma f_0,0)+K_w(U,V),\qquad U,V\in p^2\tate .
\]
Summing \eqref{bdry} over $0\le k<n$ gives the exact identity
\[
 W(pn)-\gamma W(n)=-b_n w^n n^2
 \big(nU(n)c_n+V(n)c_{n-1}\big),
\]
since $b_kc_kw^k=u_k/(-192)^k$ and the exponential accounts for
the change from $w^p$ to $w$ in the block. Since
$b_n=B_n/4^n$, $c_j\in\ZZ$ and $U(n),V(n)\in p^2\ZZ$, we
obtain \eqref{tr} with both factors $n^2$ and $B_n$
retained.

\subsection{Integral numerator away from the base}
For $p>3$ let $d(n)=\vp(B_n)$. We prove
$\vp(W(n))\ge\vp(n)+d(n)$ by induction. The case $n=1$ is clear.
For $n=pm$ we have $d(pm)=d(m)$ by the factorial valuation
formula. The two terms in
$W(pm)=\varepsilon pW(m)+(W(pm)-\varepsilon pW(m))$ have
valuations at least $1+\vp(m)+d(m)$ and $2+2\vp(m)+d(m)$,
by induction and \eqref{tr}, respectively.
For $n=pm+r$, $0<r<p$, the factorial valuation formula
gives
\[
 d(pm+r)=
 \begin{cases}
 d(m)&r\le h,\\
 d(m)+1+\vp(2m+1)=d(m+1)+1+\vp(m+1)&r>h.
 \end{cases}
\]
Indeed doubling the last digit in the second case adds a carry and
changes the upper factorial from $(2m)!$ to $(2m+1)!$.
The second expression follows from
$B_{m+1}/B_m=2(2m+1)/(m+1)$.
If $r\le h$ start at $W(pm)$, understood as zero when $m=0$.
Every added term is divisible by $p^{d(m)}$. For $r>h$ start at
$W(p(m+1))$. By \eqref{tr} and the induction hypothesis at $m+1<n$
this has valuation at least $1+\vp(m+1)+d(m+1)$. Each subtracted
term has that same lower bound from its central binomial factor.
This handles all primes away from $192$.

\subsection{The primes two and three}
Let $s(k)$ denote the number of binary ones of $k$.
Legendre's formula gives $v_2(B_k)=s(k)$ and
$v_2(n B_n/2)=s(n-1)$, the latter because
$s(n)=s(n-1)+1-v_2(n)$. We use $s(i+j)\le s(i)+s(j)$
and $s(j)\le j$. Each summand of $p_k(4)$ has valuation
$2s(i)+s(k-i)+2(k-i)\ge2s(k)$. Thus, with $d=n-1-k$,
the numerator term has valuation at least $3s(k)+6d\ge s(n-1)$.

For the ternary argument write $\mathbf{1}_E$ for the indicator of
a condition $E$. We use the following identity, also obtained
by combining \cite[Remark~42]{Sun} with \cite[Lemma~4.1]{SunLP}.
\[
 u_k=\sum_{a+b=k} G_aG_b,\qquad G_a=B_a B_{2a}.
\]
To see this, put $g_a=G_a/64^a$. As in Lemma~\ref{first},
\[
 \frac{g_{a+1}}{g_a}=\frac{(a+1/4)(a+3/4)}{(a+1)^2}.
\]
Thus $Y=\sum g_a t^a$ satisfies
$\theta_t^2Y=t(\theta_t+1/4)(\theta_t+3/4)Y$, which is
\eqref{gauss} with $\nabla=\theta_t$. Its square is killed by
$L_t(\theta_t)$ by the symmetric square computation, with powers
of $t$ placed on the left. For comparison put $q_k=b_kc_k$ and
$q_{-1}=0$. Multiply \eqref{rec} by $(n+1)b_{n+1}=(n+1/2)b_n$.
As $n b_n=(n-1/2)b_{n-1}$ for $n\ge1$, this yields
\[
 (n+1)^3 q_{n+1}=(n+1/2)R(n)q_n
 -(n-1/2)n(n+1/2)q_{n-1}.
\]
This also holds at $n=0$. The relation is exactly the coefficient
of $t^{n+1}$ in $L_t(\theta_t)\sum q_k t^k=0$.
The constant term one determines the series uniquely. Equating
coefficients in $Y^2=\sum q_k t^k$ and multiplying by $64^k$
gives the identity since $64^k q_k=u_k$.

Write $[a]_Q$ for the least nonnegative residue modulo $Q$.
From $G_a=(4a)!/((2a)!\,a!^2)$ the contribution of $Q=3^e$,
$e\ge1$, to $v_3(G_a)$ is
$\lfloor4a/Q\rfloor-\lfloor2a/Q\rfloor-2\lfloor a/Q\rfloor$.
Writing $a=Q\lfloor a/Q\rfloor+[a]_Q$ gives
\[
 \left\lfloor4[a]_Q/Q\right\rfloor-
 \left\lfloor2[a]_Q/Q\right\rfloor
 ={\bf1}_{[a]_Q>Q/4}+{\bf1}_{[a]_Q>3Q/4}.
\]
The contribution to $v_3(nB_n)$ is one precisely when
$[n-1]_Q\ge(Q-1)/2$ and zero otherwise. Indeed $n$ contributes one when
$[n]_Q=0$, while $B_n$ contributes one when $[n]_Q\ge(Q+1)/2$.
Taking the union and shifting by one gives the stated interval.
We claim for
$a+b+d=n-1$ that $v_3(G_a G_b)+d\ge v_3(nB_n)$.

Allocate the $d$ powers from $192^d$ to the levels $1\le e\le d$.
At each remaining required level with no contribution from $G_aG_b$
we have $A=[a]_Q<Q/4$, $B=[b]_Q<Q/4$ and
$A+B+d\ge(Q-1)/2$. Hence both $A,B$ are at least
$(Q-1)/2-d-\lfloor Q/4\rfloor$. This is greater than $Q/12$
whenever $Q>6d+3$. Since $Q\ge3^{d+1}$, the only exceptions to
check are $(d,Q)=(0,3),(1,9)$. In the former case $A=B=0$
contradicts $A+B\ge1$. In the latter $A+B\ge3$ and
$A,B\le2$, so both residues are at least one.
Therefore in every missing case
$Q/12<A,B<Q/4<Q/3$. At the preceding level $Q/3$ the residues are still $A,B$ and
each exceeds $(Q/3)/4$. Together they supply at least two powers.
At most one is needed there, leaving one to pay for level $Q$,
even if the preceding level already received a power from $192^d$. Distinct missing levels have distinct predecessors and no
predecessor used this way is missing. This proves the claim.
It applies term by term to the convolution, and completes
\eqref{int} since $\binom{2n-1}{n-1}=B_n/2$.

\smallskip\noindent
\emph{An example with a carry.}
Take $p=5$ and $n=15=(30)_5$. Doubling introduces one carry, and
directly $v_5(B_{15})=\lfloor30/5\rfloor+\lfloor30/25\rfloor
-2\lfloor15/5\rfloor=1$. Thus \eqref{tr} requires valuation
$2+2v_5(15)+v_5(B_{15})=5$. Evaluating with one extra digit by
the original convolution gives
\[
 W(15)\equiv2900,\qquad W(75)\equiv10500\pmod{15625}.
\]
Here $\varepsilon=-1$, so the difference in \eqref{tr} is
$W(75)+5W(15)\equiv9375=3\cdot5^5\bmod 5^6$. The asserted
precision is attained in this example.

\section{Code and reproducibility}
The public computational supplement is archived at Zenodo, \href{https://doi.org/10.5281/zenodo.25798198}{doi:10.5281/zenodo.25798198} \cite{repro}. The scripts and recorded outputs for this article are in \path{VII_Sun42/}. The finite computations are supplementary and do not certify the general proofs.

The accompanying script \texttt{verify.py} computes $p_k(4)$ by
its integer recurrence and checks initial values directly from the
convolution. It tests both conclusions using exact integers,
including lengths divisible by the prime, and tests the exceptional
cases of the reduction at five. It also verifies the example with a
carry by an independent convolution. Running \texttt{python3 verify.py}
with Python 3.9 or later requires only the standard library. We
check \eqref{tr} for $5\le p\le97$ prime and $1\le n\le130$
($2990$ pairs), and \eqref{int} through $n=1000$.
For each prime the modulus used internally is the maximum of
$p^{2+2v_p(n)+v_p(B_n)}$ over the tested lengths. The last comparison
uses the individual power for each $n$.

The additional script \texttt{check\_carries.py} uses
only the standard library. It checks the ternary inequality for
all $4\,545\,100$ triples with $1\le a+b+d+1\le300$, and tests
the unweighted sum and first-order polynomial cancellation for
all $44$ primes from $5$ through $199$.

The command
\texttt{python3 check\_reflection.py} uses SymPy (tested with 1.14.0) to check the rational
identities for the symmetric square, the change of variable and the
determinant. It verifies the specializations by reduction modulo
$s^2-s+1$. These finite checks do not establish the analytic
uniqueness or the all-length transfer.

For an independent test of Lemma~\ref{comp}, run
\texttt{python3 check\_annuli.py} with the same SymPy version.
It checks the inversion at infinity, the commutator on the nine
matrix entries, and the rank-nine system on the ten coefficients
allowed by the degree bound. The determinant and four differential
identities for $B(x)$ at zero are tested over $\Q$ through degree
$64$. For primes from $5$ through $101$ the script tests $2120$
endpoint pairs modulo $p^2$ using the least nonnegative lifts of
the allowed residues. Of the $1060$ reflected endpoints, $1014$
would change upon replacing $1-s^p$ by $(1-s)^p$ inside $f$.

\subsection{An independent convolution test}
In \path{convolution.py}, the coefficients $G_k=B_kB_{2k}$
are generated by
\[
 G_0=1,\qquad k^2G_k=4(4k-3)(4k-1)G_{k-1}.
\]
This follows by cancelling the factorials in $G_k/G_{k-1}$.
Before division, remove all powers of $p$ from both sides,
track the exponent separately, and invert only the unit.
For each prime $5\le p\le61$ put $N=\max(1024,p^2)$ and
$e_n=2+2v_p(n)+v_p(B_n)$. Square the polynomial of the first
$pN$ terms modulo $p^{1+\max_{1\le n\le N} e_n}$. Its first $pN$
coefficients give $u_k$ by the convolution in \S\ref{endproof}.
All $26\,335$ comparisons of \eqref{tr} pass, including $1087$
with $p\mid n$ and $19\,494$ with at least one carry. In $24\,473$
cases the valuation equals $e_n$. The largest length is $226\,981$.

\section*{Provenance statement}
OpenAI's ChatGPT and Codex assisted substantially with mathematical exploration, development of arguments, literature search, drafting and computational checks. This manuscript combines human-written and AI-generated text. Some parts have been checked and understood by the authors. Independent human review of the complete proof and formal verification remain pending.

\end{document}